\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,tikz}
\usepackage{booktabs,amsthm,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\hypersetup{hidelinks,pdftitle={Recognizing Orlik-Terao complete intersections in translated arrangements}}
\title{Recognizing Orlik--Terao complete intersections\\in translated arrangements}
\author{}\date{}
\begin{document}
\maketitle
\begin{abstract}
Given a finite list of linear forms on consecutive blocks of variables,
we ask whether the reciprocals of all their translates at $n$ consecutive
starts generate a complete intersection for every $n$. We retain the full boundary blocks and require nonzero constant vectors and pairwise nonproportional types. For arbitrary polynomial kernel rank we recover
relations in a finite degree window, test a labelled incidence graph,
and detect branching at the right boundary. After the forest test,
the boundary decision takes linearly many integer operations in the
number of incidences. The full recognition and first-failure problems
admit polynomial bit algorithms and certificates for dense rational input.
For block width $w$ and lag bound $r\ge1$, the least uniform test length
is $\max(3,3wr-1)$. We construct integer witnesses and classify equality
at the minimum number of types. For families passing the test we determine
when the increments of the equation counts stabilize and derive length
generating functions. We also compute the degree of the reduced singular
locus for trees of circuits with an extra independent form.
\end{abstract}

\section{Introduction and Motivation}\label{intro}

Place two forms $x_i+2x_{i+1}$ and $x_i+x_{i+2}$ at each of $n$ consecutive sites, retaining the two trailing variables. Which equations cut out the closure of the coordinatewise inverses of their values? At two sites the four values vary independently. At three sites we obtain a relation. Writing the forms as $a_i,b_i$ in the indicated order gives
\[
 a_i+a_{i+2}=b_i+2b_{i+1}.
\]
Substituting inverse coordinates and clearing denominators gives a cubic. At four sites two such cubics suffice. At five sites the three translates still account for all linear dependencies of the original forms, yet their supports now meet in a triangle, at three distinct forms. The reciprocal ideal ceases to be a complete intersection. Sections~\ref{ext} and~\ref{app} justify these claims.

How far must we look to generate the linear relations? How much
farther must we look to detect a cycle among their supports? The
local coefficients can be known long before the number of sites.
A sharp finite test must explain how a long run of successes can
still end in failure.

\paragraph{Input and output.}
Each column of a polynomial matrix encodes one local form. We
require nonzero constant vectors and pairwise nonproportional columns.
We decide whether the reciprocals generate a complete intersection
at every positive length. We return a certificate of universal success
or the first failing length with evidence of failure and minimality.
We work over $\mathbb C$ and give bit bounds for rational coefficients.

Theorem~\ref{rec} separates recovery of the relations from the
combinatorics of assembling them. Even a forest of translates can
fail the test. Restricting the starts forces cancellations at missing
points, where three branches can obstruct success despite every
pair passing the test.

To prove Theorem~\ref{sharp} we bound the number of mergers across a cut. Two overlap distances attain the resulting test length.

\section{Main Results}\label{main}

Let $w,r,m$ be positive integers (width, lag bound and number of types). At starts $0\le i<n$ take the forms
\[
v_{ij}=\sum_{s=0}^r a_{js}x_{i+s},\qquad 1\le j\le m,
\]
where each $x_i$ is a column of $w$ independent complex variables. Use all $n+r$ columns, with no end constraints. Each coefficient $a_{js}$ is a complex row of length $w$. Each row $a_{j0}$ is nonzero and the concatenated rows are pairwise nonproportional. Write $q$ for the minimum over types of their last nonzero lag. Let $E_n$ denote the list of normals and call length $n$ good if the subalgebra generated by their reciprocals in the rational function field is a complete intersection (CI). Equivalently the kernel of $\mathbb C[y_e:e\in E_n]\to\mathbb C(x)$ sending $y_e$ to $1/v_e$ is generated by a regular sequence. Length zero is good.

The nonzero constant vectors distinguish different starts, so each $E_n$ is simple. Set $D=wr$. Write the first bad length as $\infty$ when all lengths are good.

Write $A_s=(a_{1s}^{\mathsf T},\ldots,a_{ms}^{\mathsf T})$ and
\[
 M(z)=\sum_{s=0}^r A_s z^s,\qquad
 \rho=\operatorname{rank}_{\mathbb C(z)}M,\qquad k=m-\rho .
\]
The kernel rank $k$ refers to this polynomial model. The nullity of
the finite list $E_n$ generally depends on $n$.

\begin{theorem}[Recognition at arbitrary kernel rank]\label{rec}
The algorithm in Section~\ref{alg} accepts exactly the inputs good
at every length. For $k>0$ it uses the points of degree at most
$(\rho+1)r$ to recover candidate relations. If recovery and the labelled
graph test succeed, the candidates form a polynomial kernel basis.
Writing $d$ for their largest exponent, one then has $d\le\rho r$,
and any finite first failure is at most $d$. With $e$ terms in this
basis the remaining yes/no decision uses $O(e)$ integer additions,
subtractions and comparisons and $O(e)$ words.
\end{theorem}

\begin{theorem}[Effective recognition]\label{bits}
For dense rational input the first bad length, or absence of one, can be certified and computed in deterministic polynomial bit time. The linear operation count in Theorem~\ref{rec} excludes basis recovery,
the search for the first failure and certificate processing.
\end{theorem}

\begin{theorem}[Sharp uniform test]\label{sharp}
Bad lengths form a final interval, possibly empty. Over all finite type lists the largest finite first failure is
\[B=F(w,r)=\max\{3,3wr-1\}.\]
Thus goodness at $B$ decides goodness everywhere. Already $w+1$ integer types attain equality. No smaller list attains equality.
For exactly $2\le m\le w+1$ types the optimum is
$\max\{3,3(m-1)r-1\}$. One type always gives independence.
\end{theorem}

The test in Theorem~\ref{sharp} uses just the configuration at the
stated length. Its proof in Sections~\ref{bounds} and~\ref{ext}
is independent of the polynomial basis algorithm. It bounds the fallback search when the graph or window test fails. Theorem~\ref{equal}
classifies extremal inputs with $m=w+1$.

We also study the equations when recognition succeeds. The
increments in the numbers of minimal equations of each degree
stabilize by $\rho r$, and the sharp maximum for fixed positive
$k\le\rho$ is $(\rho-k+1)r$ (Theorems~\ref{onset} and~\ref{near}).
Theorem~\ref{sing} gives a degree formula for the reduced singular
locus under the additional hypotheses stated there.

\section{Related Work and Preliminaries}\label{prelim}

For a finite list of nonzero pairwise nonproportional linear forms, use the vector matroid of the forms. Its independent sets are the linearly independent sublists. Call the list good when its Orlik--Terao algebra, generated by the reciprocals, is a complete intersection.
A circuit is a minimal dependent set. Components are generated by membership in a common circuit. A coloop belongs to none. In a total order, a broken circuit is obtained by removing the least point of a circuit. The subsets containing no broken circuit form the broken circuit complex. Its $h$-vector consists of the coefficients of $\sum_F t^{|F|}(1-t)^{r_0-|F|}$ over its faces, where $r_0$ is the matroid rank. Parallel connection along one common point retains both lists of circuits and adds unions of two circuits through the common point with that point removed.

This matroid is simple. Passing to the quotient by the common kernel makes the arrangement essential without changing the algebra. Le and R\"omer~\cite[Theorem 4.16]{LR} characterize CI by the existence of an ordering with disjoint minimal broken circuits. The order can depend on the configuration. Failure for one prescribed order is inconclusive. Le~\cite[Theorems 1.2 and 1.3]{L} identifies goodness with symmetry of the broken circuit h-vector after trimming trailing zeros, and equivalently with each component being a coloop or an iterated parallel connection of circuits. Thus our length tests also decide Gorensteinness.

For papers with preprints cited below, theorem numbers refer to those versions. The labelled graph of \cite[Remark 4.3 and proof of Theorem 4.16]{LR} already detects cycles with distinct intersection labels. We retain the points as vertices, so several circuits at one point give a star. The obstruction theorem of \cite[Theorem 5.7]{minor} distinguishes ordinary minors $U_{2,4},M(K_4)$ from parallel minors $M(K_{2,j})$, $j\ge3$. A flat contains every listed point in its span. Here $U_{2,4}$ is the uniform rank-two matroid on four points, and $M(G)$ denotes the cycle matroid of a graph $G$. We need inheritance only for flats. Our contribution concerns the length parameter, including sharp witnesses and a certificate procedure that avoids searching through orders.

Proudfoot and Speyer~\cite[Theorem 4]{PS} give the universal
Gr\"obner basis of circuit equations and the broken circuit degeneration.
Terao~\cite[Theorem 1.4]{T} relates the Hilbert series to the arrangement
Poincar\'e polynomial. The finite product for disjoint minimal broken
circuits is already in \cite[Theorem 4.9]{LR}. We use these facts at
each length and study the change in the factors with length.
On the geometric side, Sanyal, Sturmfels and Vinzant~\cite[Corollaries
25--26]{SSV} describe singular strata of reciprocal planes by
contractions. In Section~\ref{app} we give a direct calculation with
the circuit equations for a restricted family and sum the degrees
over its components.

In the matroid arguments a point means an indexed normal. Its \emph{start} is the
first block with a nonzero coefficient. Nullity is the dimension of the relation space. A circuit relation is unique
up to nonzero scalar. We call the circuit \emph{closed} if it is a flat.
In an incidence graph we keep a vertex for each selected circuit
and one for each point, including isolated points. A forest is an
acyclic graph. In a multigraph, two parallel edges constitute a cycle.

\section{Circuit Forests and Polynomial Kernels}\label{forest}

\begin{lemma}[Finite forest criterion]\label{pieces}
In a good configuration the closed circuits form an incidence forest and their relations form a basis. In each flat the internal members give a basis there. Conversely any family of circuits forming an incidence forest with cardinality equal to nullity proves goodness.
\end{lemma}

\begin{proof}
In the parallel decomposition, gluing at a point identifies two point vertices of disjoint trees. The rank drops by one from the sum, so the two spans meet just in the shared line. By simplicity old closed circuits stay closed. By \cite[Section 2.5]{L} a mixed circuit omits the shared point but spans it, and splits into two circuits on restoring it. Thus precisely the original circuit pieces are closed. Nullities add and the two relation spaces meet trivially. Splitting a circuit in a flat restores only points of that flat, and its relation is obtained by eliminating the restored coordinate. Recursion proves the basis assertion since support reduction expresses every relation through circuits.

Conversely root each tree at a point and take circuits in parent-first order. Each introduces all but its parent as fresh points, giving independent relations, hence a basis by count. No combination involving a later circuit can be supported in an earlier prefix, by considering the last nonzero coefficient. Thus each circuit increases rank by its size minus two, meeting the preceding span exactly in its parent line. A mixed circuit cannot contain the parent, since one side together with the parent would already be dependent. Both partial sums are nonzero multiples of the parent. Conversely two minimal sets avoiding and spanning the parent, one on either side, are independent separately and dependent together. A proper dependence would force a smaller spanning set on one side. A first circuit at an isolated point simply starts a component. Distinct trees have independent spans by the basis property. This proves the converse.
\end{proof}

In particular flats inherit goodness. Removing start zero leaves
the flat cut out by vanishing of the constant block. This flat is a
translated copy of $E_{n-1}$, proving the interval assertion of
Theorem~\ref{sharp}. Removing the last start need not give a flat.

\subsection{Finite deletion}
For a current list $E$, perform the following operation until it stops.

Take a row basis of the current space of dependencies. Group nonzero
columns of this basis matrix by proportionality into series classes. For each maximal
class $S$ of size at least two, take a row active there and sum the
original points on $S$ weighted by that row. If zero, record this
relation. If proportional to a remaining point, complete the relation
with that point and record it. In either case remove just $S$ and
restart. Stop at independence and reject if dependent with no move.

\begin{lemma}[Deletion]\label{del}
Deletion terminates at independence precisely for good lists,
regardless of ties. On success it records all closed circuits exactly once.
\end{lemma}

\begin{proof}
Write $R=E\setminus S$ and let $z$ denote the weighted sum on $S$.
Projection of relations onto $S$ has dimension one with full support. Thus every proper subset is independent modulo the span of $R$, making $R$ flat. If $z=0$, $S$ is a direct circuit summand. Otherwise $S$ is independent and its span intersects the remaining span precisely in the line of $z$. If represented by a remaining point $e$, adjoining $S$ glues a circuit at $e$ by the mixed-circuit argument of Lemma~\ref{pieces}. For a coloop $e$ this creates a separate circuit. Each deletion therefore preserves goodness in both directions.

In a dependent good list choose a nontrivial incidence tree. Root it at a shared point if possible and otherwise at any point. Choose a deepest circuit. Its private points form one whole series class in the piece basis, with at least two members. Only their columns are supported exactly on that row. Their sum with the row coefficients is zero for a standalone circuit and otherwise a multiple of the parent point. Invertible basis changes preserve the classes. Thus any sequence works and a dependent stalled flat proves failure.

A recorded circuit is closed. A further point in its span would, after
subtracting a multiple of the recorded relation to eliminate $S$, give
a dependence on at most two distinct remaining points. The restriction
line on $S$ also shows that nullity drops by one. On success all earlier
remainders are flats, so the recorded closed circuits persist in the
original list and exhaust the basis by count.
\end{proof}

\subsection{The polynomial encoding}
Let $R=\mathbb C[z]$, $F=\mathbb C(z)$ and $K=\ker_R M$.
The point $(j,i)$ is the column $z^iM_j$. Its degree is $i+\deg M_j$.
Coefficient comparison identifies the relations of $E_n$ with
\[
 \{f\in K:\deg f<n\},\qquad \deg f=\max_j\deg f_j,\quad \deg 0=-\infty .
\]
A term in $f_j$ with exponent $i$ represents the coefficient of
$(j,i)$. In $E_\infty=\bigcup_n E_n$ allow only finite supports.
Call a closed circuit of $E_\infty$ with minimum start zero normalized.
The module $K$ is free of rank $k$ since $R$ is a principal ideal
domain and clearing denominators recovers the rational kernel.

\begin{lemma}[Normalized circuits]\label{norm}
Under universal goodness the normalized circuit relations form
an $R$-basis of $K$. Their nonnegative translates form a forest.
\end{lemma}

\begin{proof}
Every bounded degree window is a flat by the degree constraint
in a sufficiently long list and in the union. Every finite relation
lies in one such window. Thus all closed circuits of the union give
a complex basis of relations with forest incidence, since any finite
subfamily fits in one window. Starts at least $i$ form a flat by
the nonzero constant terms and are a shifted copy of the union.
Consequently these circuits are exactly all nonnegative translates
of the ones starting at zero. Expanding polynomial coefficients
shows that the latter form an $R$-basis of size $k$. They are
primitive, meaning that the entry gcd is a unit. Indeed division by a common nonunit would still give a relation, contradicting the basis property.
\end{proof}

\section{The Recognition Algorithm}\label{alg}

Compute $\rho$ by elimination over $F$, or take the maximum of
the ranks at $0,1,\ldots,\min(w,m)r$. A nonzero maximal minor has
degree at most $\min(w,m)r$, proving the latter rule. Accept immediately
if $k=0$. Otherwise use the following tests.

\begin{enumerate}
\item In the flat $W$ of all points of polynomial degree at most
$L=(\rho+1)r$ with nonnegative starts, perform the deletion of Lemma~\ref{del}.
Reject on a stall. Keep the recorded relations of minimum start zero.
No separate module basis test is needed by Lemmas~\ref{recover} and~\ref{lift}.
\item Join each vector to its types by one edge per term labelled by
its exponent. Thus a vector at time $t$ is joined in the lift to the point of type $j$ at time $t+a$ for each such edge $(j,a)$. Require every component to be a tree or to have just
one cycle, counting double edges. On each cycle require nonzero
label sum, counting vector-to-type steps positively and reverse steps
negatively.
\item Let $d,H$ be the maximum and sum of all labels. Accept if
$d=0$. Otherwise take copies of each vector at shifts
$-d\le t<dH$, replacing each incident type $j$ of label $a$ by the
point $(j,t+a)$. Call points at times at least zero missing.
While a missing point has degree one delete its incident vector copy
with all its edges. Accept precisely if no missing point now has
degree at least three.
\end{enumerate}

\newpage
\paragraph{Pseudocode.}
Here \textsc{Graph} refers to the second test. The procedure
\textnormal{\textsc{Branch}} returns true if pruning leaves a missing point of
degree at least three. Times are measured relative to the first
omitted start, so that visible points have negative time.
\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
Recognize(M, first):
    compute rank rho and kernel rank k
    if k = 0: return ALL
    L = (rho+1)*r
    W = {(j,i) : 0 <= i <= L - deg(M_j)}
    record = Delete(W)
    if record stalls: go to fallback
    G = relations in record with minimum start zero
    if Graph(G) fails: go to fallback
    d = maximum exponent in G
    H = sum of exponents in G, with multiplicities
    if d = 0 or not ThresholdFailure(G): return ALL
    if not first: return BAD
    return least n in [1,d] with Branch(G,n), by bisection
fallback:
    if not first: return BAD
    return least n in [1,B] with Delete(E_n) stalled, by bisection

Branch(G,n):
    take all copies at shifts max(-d,-n) <= t < d*H
    attach a term (j,a) of each copy to (j,t+a)
    queue all missing points of degree one
    while queue is nonempty:
        pop a point and skip it if now isolated
        remove its unique incident copy and all edges of that copy
        enqueue newly exposed missing leaves
    return whether some missing point has degree at least three
\end{verbatim}
\end{minipage}\par\medskip
\noindent The procedure \textsc{ThresholdFailure} in Section~\ref{linear}
implements the third test without expanding the copies. For a simpler
implementation one can call \textnormal{\textsc{Branch}}$(G,d)$ instead.
The bisection calls retain their length constraint.
A successful run can retain its relations for verification. On failure
one can recover finite witnesses at the transition as in
Section~\ref{cert}.

\subsection{Why pairs miss a boundary obstruction}
\label{six}To independent $X,Y,Z$ append
$A=zX+Y$, $B=z^2X+Y$, $C=zX+Z$.
The three defining relations give a module basis by their private
coordinates and are primitive type circuits. The sole cycle runs
through $X,Y$ and the first two relations with displacement of
absolute value one. In any pair, missing coordinates of the appended types remove
all nonnegative starts and missing points then have degree at most
two. At length one only the first and third meet at missing $X_0$
in relative time, while the second is removed at $X_1$.
At length two the first and third at $-1$ and second at $-2$
survive together at $X_0$. Thus even a forest of all translates and
success of every pair do not suffice.

\section{Correctness and Complexity}\label{correct}

\subsection{Recovering the kernel}
Write $W$ for the finite window in Section~\ref{alg}. It is a flat
in $E_{L+1}$ and in the union by the degree condition. Thus a stall
precludes universal goodness. If every length is good, the recorded
start-zero circuits are normalized. By Lemma~\ref{norm} their translates
form a forest, so the graph test below must succeed.

\begin{lemma}[Window recovery]\label{recover}
When deletion succeeds in $W$, the $k$ start-zero relations
are independent at $z=0$ and span the kernel over $F$.
\end{lemma}

\begin{proof}
Suppose now only that deletion finishes in $W$. Write $A$ for
the matrix of recorded start-zero relations. Positive starts in
$W$ form a flat by evaluation at zero. Their closed circuits span
exactly the kernel of restriction of relations to start zero.
The remaining basis vectors thus have independent images, the
columns of $A(0)$. Every recorded circuit shifts back by its least
start $i$ to a closed circuit in $W$. Indeed, any point in its span has
degree at most $L-i$ and shifts forward into $W$. Hence every window relation lies in the polynomial span of the columns of $A$. Fix a nonzero minor of order $\rho$ of
$M$. Solving on its rows for each nonpivot column and clearing
the determinant gives $k$ independent relations over $F$ by their
free coordinates. The selected rows span over $F$, and all entries
are minors of degree at most $\rho r$, so these relations fit in
$W$. Thus $A$ has at least $k$ columns. Independence at zero gives independence over $F$ and the opposite bound.
\end{proof}

\begin{lemma}[Lifting and saturation]\label{lift}
The graph test is equivalent to acyclicity of the incidence graph
of all integer translates. After successful recovery and this test,
the recorded start-zero vectors form an $R$-basis. Each has degree
at most $\rho r$.
\end{lemma}

\begin{proof}
Any finite cycle shifts into nonnegative time. A component
with more edges than vertices taken with $N$ shifts has more edges than vertices for large $N$ since the vertex count grows by at most the component order per shift plus a bounded end correction, contradicting acyclicity.
A zero-sum simple cycle lifts to a cycle. Conversely a cycle upstairs
projects to a closed walk without immediate reversals even cyclically,
since each incident edge has a unique lift at a given vertex.
In a tree this is impossible and in a unicyclic component it winds
around the cycle in one direction, so cannot have zero displacement
under the test. This proves the equivalence.

For any $s>0$ columns on $u$ types the graph test gives
$3s\le e\le s+u$ for their term count. Here $e$ counts edges with multiplicity, and each vector has at least three terms by simplicity. Some type has degree one,
since otherwise $2u\le e$ would give $u\le s$ whereas $u\ge2s$.
Its monomial rules out a dependence with precisely these active
columns at any nonzero scalar. Together with independence at zero
this gives full column rank everywhere. In the expansion of a
polynomial kernel vector over $F$, solve locally using a minor
nonzero at each given scalar. No coefficient has a finite pole,
so all are polynomial. Thus we have an $R$-basis, and each
column is primitive.

The same inequality gives $2k\le m$. We show that the kernel
on the types used by a single basis vector $g$ is one-dimensional. For $s>0$ other vectors let $t$ count
types outside the types of $g$, and $l$ count terms inside.
Including $g$ gives $3s\le e\le s+t+1$ for the other vectors alone
by subtracting at least one term per type of $g$. Thus $t\ge2s-1$.
If every outside type occurs in two or more vectors then $s\ge2$
and $2t+l\le e$, so $t\le s+1-l$. This forces $s=2,l=0,t=3$,
contradicting $e\le s+t$ for this disjoint family.
An outside type occurring in only one of these other vectors prevents cancellation over
$F$ for any nonempty set of active other vectors. Thus the kernel
on the types of $g$ is one-dimensional over $F$.
For $u$ such types the signed maximal minors on $u-1$ independent
rows, divided by their gcd, therefore recover $g$ up to scale.
Its degree is at most $(u-1)r\le\rho r$, so all its points fit in
$W$.
\end{proof}

Consequently, under universal goodness these vectors exhaust
the normalized circuits by Lemma~\ref{norm} and the count $k$.
We next work with any module basis with acyclic lift and at
least three terms per vector.

\subsection{The right boundary}

\begin{lemma}[Finite pruning]\label{prune}
For $d>0$, length $n$ fails exactly when
\textnormal{\textsc{Branch}}$(G,n)$ returns true. When $d=0$ all lengths are good.
\end{lemma}

\begin{proof}
At length $n$ subtract $n$ from all times. Dependencies are precisely
finite combinations of copies starting at $t\ge-n$ vanishing on
missing points, uniquely by the module basis. Copies before $-d$
are free. Among active copies with $t\ge0$ let there be $b$ copies,
$E$ edges, $P$ adjacent points and $c$ components in their incidence
forest. All these points are missing. Since $P=E-b+c$, at least
$2P-E\ge b+2c$ points have degree one there. Each requires an edge
from negative time, of which at most $H$ cross the cut (at most $a$
per label $a$ counted with multiplicity). Hence $b\le H$. Each
component reaches a negative copy through such a leaf, and successive
copies sharing a point differ by at most $d$ in time. Thus every
active nonnegative start is at most $-1+bd$. This proves the cutoff
with lower endpoint $\max(-n,-d)$.

A missing leaf forces the coefficient of its incident copy to vanish. Removing it preserves the solution space on the remaining copies. If all remaining nonisolated missing points have degree two,
eliminate each by combining its two copies in the unique cancelling
ratio. This contracts a path in a forest, so there is no other
overlap and the new support has size at least four. These substitutions
parametrize the solution space freely after the last elimination.
Together with free left copies they give a forest basis. Each support
is a circuit. Any combination involving another vector leaves at
least two points outside the support, by taking a farthest active
vector rooted at the given vector (root a separate component at a
point). Its nonparent points cannot cancel. Lemma~\ref{pieces} applies, also
when $d=0$.

Conversely choose three incident copies at a surviving missing point
$x$. In each branch follow every other missing neighbor of a chosen
copy and choose one child copy at each such neighbor. Finiteness and
minimum missing degree two ensure termination at retained points.
Cancelling internal missing points gives one free scalar per branch
with support $\{x\}\cup P_i$, where the retained sets $P_i$ are
disjoint of size at least two by the contraction count.
Any combination using copies outside this connected subtree with
all its adjacent points leaves at least two outside points by the
same farthest-vector argument in the original forest. Hence even
allowing one extra retained point cannot introduce an outside copy.
On the union of the three sets there are exactly two degrees of
freedom, from one equation at $x$ with three nonzero coefficients.
In particular each nonzero branch scalar uses its entire $P_i$.
Each pair of sets forms a closed circuit, since using the third
requires at least two additional points. Three such circuits in
dimension two contradict Lemma~\ref{pieces}. The test stabilizes at $n=d$ because the lower endpoint stops moving,
and flat inheritance gives binary search up to $d$. With $e$ terms
the queue for pruning processes at most $ed(1+H)$ edges in linear
time in that bound. This is a numerical lag bound, not a polynomial
bound in the bit length of sparse exponents.
\end{proof}

This proves the decision and first-failure assertions in
Theorem~\ref{rec}. On earlier rejection the fallback uses the
independent bound in Theorem~\ref{sharp}.

\subsection{A linear number of operations for the boundary}\label{linear}
After the graph test, failure at some length means that a finite
selection of integer translates touches each incident missing point
at least twice and one at least three times. Indeed take the
surviving copies above. Conversely choose the length large enough
to include all negative starts. The same leaf count bounds the
nonnegative starts of the selection, which survives pruning.

This criterion refers to finite sets of copies, with no coefficients
to solve for. Cut a lifted edge. Send the exclusive upper threshold on the
receiver time for finite support from the sender side. A vector
must be selected and support all other incident points. A point
can stop at negative time or must obtain another selected vector.
Feasible times are downward closed by translation. All sufficiently
negative receiver times work, since the nearby points can then all
stop. The thresholds may initially be viewed in $\mathbb Z\cup\{+\infty\}$. With $a_f$ the
edge label and $X_f,Y_f$ the vector-to-point and reverse messages,
respectively, this gives
\[
 X_f=a_f+\min_{g\ne f}Y_g,\qquad
 Y_f=-a_f+\max(\{0\}\cup\{X_g:g\ne f\}),
\]
where alternatives are at the sender. Finite branches glue without
overlap in the lifted forest. If the obstructing point has time $t\ge0$,
translate the entire selection by $-t$. Every newly negative point
may stop. Thus failure is equivalent to three strictly positive
incoming thresholds at a single type, rooted at time zero.

Peel leaves, sending inward, then propagate outward in reverse
order after solving any remaining cycle in both directions.
In either direction one turn composes translations and clamps,
hence acts by $x\mapsto\min(U,\max(V,x+c))$ with endpoints
the images of the two infinities in decreasing order. Both are
finite because points impose lower bounds and each cycle vector has
an off-cycle tree input imposing an upper bound (tree messages
are finite by induction). The signed displacement $c$ is nonzero.
For $c>0$ the map strictly increases any argument below $U$
and fixes $U$. For $c<0$ it strictly decreases any argument above
$V$ and fixes $V$. Since its range is $[V,U]$, this proves uniqueness
and identifies the thresholds defined by finite support. A second turn recovers intermediate values.
Keeping two extrema with multiplicities per vertex gives $O(e)$
integer additions, subtractions and comparisons and $O(e)$ words
for $e$ terms, including parallel edges. This excludes window
extraction and does not charge bit operations at unit cost in
a bit complexity estimate.

\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
ThresholdFailure(G):
    peel leaves, recording order and sending inward messages
    for each remaining cycle and each direction:
        sum the signed labels in that direction to obtain c
        start at +infinity if c > 0 and at -infinity otherwise
        traverse twice using the message equations
    send messages out of cycles and undo peeling in reverse order
    return whether any type has three positive incoming messages
\end{verbatim}
\end{minipage}\par\medskip
Here a peeled tree component with no cycle starts the outward pass
at its last vertex. Only incident types need to be stored.
This proves the operation bound in Theorem~\ref{rec}.

\subsection{Dense input and certificates}\label{cert}
\begin{proof}[Proof of Theorem~\ref{bits}]
In this subsection $E$ is a finite current list and $R=E\setminus S$
is the remainder of a deletion.

For success give deleted index sets in order. Verify at each step
\[\operatorname{rank} E-\operatorname{rank} R=|S|-1,\qquad
\operatorname{rank}(E-i)=\operatorname{rank} E\quad(i\in S).\]
These are exactly the projection and support tests. Require size at least two and either dependence of $S$ or containment of an outside point in its span, then final independence. Maximality is unnecessary here. For failure provide the stalled set, check flatness against every excluded point and recompute dependence and absence of moves. Flatness is transitive.

Test $B$ first. On failure bisect using the interval property and certify failure at $n$ and success at $n-1$. Otherwise certify success at $B$. For $N=mB$, $H_0=N+w(B+r)$ the certificates use $O(N\log(N+2))$ bits. Each of at most $N$ deletions costs $O(H_0^3)$ field operations including grouping by pairwise comparisons, giving $O(H_0^4\log(B+1))$ overall. Verification is polynomial even with repeated rank tests. Clear denominators and recompute from original rows at every stage. Pivot elimination solves for combinations of selected rows on pivot columns, so Cramer's rule and the determinant bound give polynomial bit lengths for coefficients and residuals. More explicitly, for at most $\tau$ input bits per type, clearing each normal separately gives minors of $O(H_0(\tau+\log(H_0+1)))$ bits by Hadamard's inequality. Residual entries are ratios of bordered minors to pivot minors. Reduce fractions after each arithmetic operation and discard the partial sums defining $z$ before the next deletion. Normalization and sums of polynomially many products preserve polynomial bit length.
For the direct algorithm the window has at most $m(L+1)$ points
in $w(L+1)$ coordinates, with $L=(\rho+1)r$. The same elimination
bounds apply. Normalizing a circuit relation on its own support uses
only ratios of minors. The label sum $H$ is at most $ed$, so even explicit
pruning is polynomial for dense input. In the threshold method the
finite extrema are obtained from zero by additions along branches
and at most two cycle traversals per direction, hence have polynomial
bit length as well.
\end{proof}

\subsection{Certificates for Theorem~\ref{rec}}
For a positive answer supply a specialization attaining rank
$\rho$, the polynomial columns and, when $d>0$, a successful
finite deletion or full-nullity circuit forest at length $d$. An integer from zero through
$\min(w,m)r$ suffices by the degree of a nonzero maximal minor.
The verifier takes the observed rank as a lower bound and checks
that the complementary number of columns are relations with
independent constant terms, giving the opposite bound. Check
the graph condition as well. The no-pole proof applies verbatim,
and the boundary proof uses only this basis, its forest and
vector degrees in the incidence graph of at least three (also
checked directly). Thus success at $d$ suffices. For an empty
basis take $d=0$. Independent constant terms must be checked
for externally supplied columns since window recovery was skipped.

For a first failure one may instead supply successful circuit
forests of full nullity at every earlier positive length and a
dependent flat with no legal deletion at the claimed length.
Check circuit minimality and flatness by ranks and enumerate
all maximal proportional classes on the flat. The finite criterion
proves soundness. Running deletion at successive lengths after
a negative decision produces these data since each remainder
is flat. This longer format avoids reliance on bisection and
can cost more space than the preceding two-length certificate.
For rational input, verify the type, lag and coordinate order
against the original coefficients before checking any witnesses.

\section{Sharp Finite Test Bounds}\label{bounds}

We prove the upper bound of Theorem~\ref{sharp}. Early rejection
in Section~\ref{alg} need not give a bad length as small as $\rho r$.
Instead we keep track of how many components can still merge across
a fixed set of columns.

\subsection{Stabilization of the boundary space}

Pad vectors with zeros indefinitely. Write $U_t$ for the part of $\operatorname{span} E_t$ supported on the first $r$ columns, identified with a subspace of dimension at most $D$. Let $A_s$ have columns $a_{js}^{\mathsf T}$. With $u=(u_0,\ldots,u_{r-1})$,
\[
U_{t+1}=\{(A_0c,A_1c+u_0,\ldots,A_{r-1}c+u_{r-2}):
u\in U_t,\ A_rc+u_{r-1}=0\}.
\]
Indeed the suffix contribution must vanish beyond column $r$. Right extension makes this sequence increasing from zero. The first equality at $U_h=U_{h+1}$ persists by the recurrence, with $h\le\dim U_h\le D$.

For $r=1$ the output above consists only of $A_0c$. For any $r$, the projection of relations at length $t+1$ onto their first block is exactly
\[L_t=\{c:A_0c=0,\ -(A_1c,\ldots,A_rc)\in U_t\}.\]
The scalar type $1+0z$ shows why the condition at zero matters. The kernel consists of suffix relations, so the nullity increment stabilizes for $t\ge h$. Matching the first coefficients with a relation using at most $h$ following blocks and subtracting proves inductively that relations of at most $h+1$ consecutive blocks span.

\subsection{Counting merges across a cut}

Here and below, shortness for a window refers to the entire supports of the participating normals, even at the right end. Here $d$ is a window parameter, independent of the exponent bound in Theorem~\ref{rec}. Allow any $d\ge r$ such that relations are spanned by relations whose points fit in $[i,i+d]$ for some start $i$. Ordinarily take $d=h+r$. Put $p=d-r$.
For each start $i$ take the flat of points supported in columns $[i,i+d]$. Collect its closed circuits with minimum start $i$ into a family $S_n$ over all starts. Closure inside a flat implies global closure. In a good configuration the short relations split inside these flats by Lemma~\ref{pieces}. Each resulting piece also fits its own window since its minimum start cannot be earlier. Independence therefore forces $S_n$ to contain every piece. For the reverse implication the selected circuits are already circuits of the full configuration, so the converse of Lemma~\ref{pieces} applies. Hence goodness is equivalent to forest incidence and $|S_n|$ equal to nullity.

Use the fixed set $X$ of all points supported in columns $[0,d-1]$ and let $Y_t$ consist of starts $p$ and later at length $t$. Take
\[T=\max(d-q,p+h).\]
For $t\ge T$ every point of $X$ is present since its start is at most $d-1-q$. The two sets cover $E_t$ and can overlap. Record the incidence partition $P_t$ on $X$ (connectivity through the entire graph).

\begin{lemma}[Cut bound]\label{cut}
Suppose $E_T$ is good and $b$ of its matroid components
meet both $X$ and $Y_T$. Then $b\le D$. Success through
$T+\max(1,b)$ forces universal goodness.
\end{lemma}

\begin{proof}
On prepending one block, old windows shift intact. The new window at zero sees precisely the new points and the shifted copy of $X$, so its circuit list is fixed. The new recorded set uses only new points and shifted old recorded points. Contract each old tree to a vertex, keeping parallel edges when adding the new circuit vertices and edges. Untouched trees may be ignored. Contraction preserves cycle rank, hence from a good length the partition determines the forest test and next partition. The count discrepancy $|S_t|-\operatorname{nullity}(E_t)$ also has constant increment by the projection formula. Identify recorded points by start and type. Success at both ends of a step forces this increment to be zero. If the partition is unchanged, every subsequent step uses the very same contracted graph and count increment. Thus two consecutive good lengths with equal partitions force perpetual success, even for empty $X$.

During success incidence components coincide with matroid components by Lemma~\ref{pieces}, since a minimal relation cannot split across trees. Under right extension ordinary circuits survive, so the partitions only coarsen. We do not assume that closed circuits stay closed in this direction.

Figure~\ref{fig:cut} illustrates the overlap. For $t\ge T$ the space
\[\mathcal I=\langle X\rangle\cap\langle Y_t\rangle\]
is fixed. Indeed the intersection is supported in $[p,d)$. The part of the suffix span supported there is $z^p U_{t-p}=z^p U_h$ because $t-p\ge h$. Let $b_0=\dim\mathcal I\le D$.
\begin{figure}[ht]\centering
\begin{tikzpicture}
\fill[teal!15] (4,0) rectangle (7,2);
\draw[very thick,blue] (0,1.5)--(7,1.5) node[pos=.30,above] {$X$ (whole supports)};
\draw[very thick,red] (4,.5)--(10,.5) node[pos=.74,above] {$Y_t$ (starts $\ge p$)};
\foreach \x/\v in {0/0,4/p,7/d,10/{t+r}}
\draw[dashed] (\x,2)--(\x,0) node[below] {$\v$};
\node at (5.5,2.4) {$r$ columns};
\end{tikzpicture}
\caption{Half-open column ranges. Every vector of $\mathcal I$ is supported in the shaded strip even if the two representations use disjoint point sets.}\label{fig:cut}
\end{figure}
Assume success at least through $T$. At length $T$, component spans form a direct sum, as a dependence among their bases would contain a crossing circuit. Projecting both representations of each vector gives
\[\mathcal I=\bigoplus_C (\langle X\cap C\rangle\cap\langle Y_T\cap C\rangle).\]
Each component meeting both sets contributes positive dimension. A shared point suffices. Otherwise a circuit crossing the two parts exists by connectivity and its partial sum with relation coefficients is nonzero by minimality.

Every component $C$ missing $Y_T$ stays isolated. Split a later circuit relation between $X$ and its complement, assigning all shared points to $X$. Its sum on $X$ belongs to $\mathcal I$ and can therefore be canceled using $Y_T$. In this relation at length $T$ the part on $C$ vanishes separately, precluding any later circuit crossing out of $C$. Thus only $b\le b_0$ initial classes meeting both sets can merge. At most $\max(0,b-1)$ strict changes occur. Success through $T+\max(1,b)$ forces an unchanged step and hence perpetual success.
\end{proof}

For $d=h+r$ we have $T=h+\max(h,r-q)\le2D$. This gives the bound three for $D=1$. For $D\ge2$ and $h<D$ we have $T\le2D-1$, so Lemma~\ref{cut} gives $T+\max(1,b)\le3D-1$ whenever $E_T$ is good.

\subsection{The last possible stabilization}

Assume $h=D\ge2$. Each increment is one and $U_D$ fills the ambient boundary space. Projection to column zero makes $A_0$ surjective. Write $M(z)=\sum_s A_sz^s$ and let $W$ be the complex span of its polynomial columns. The top coefficient map on $W$ has kernel $U_1$, so
\[w\le\dim W=1+\operatorname{rank} A_r\le w+1.\]
If the dimension is $w$, constant coefficient projection is injective on $W$. Reading the earliest term gives a direct sum of copies of the one-start configuration. Thus any failure already occurs at length one.

Otherwise choose $w+1$ basis types for computing dependencies between copies of $W$. This preserves every $U_t$. In the recurrence the domain of admissible pairs has dimension $1+\dim U_t$ by surjectivity of $A_r$. Its kernel under the displayed output map identifies with $L_t$ for these types, because $c$ determines $u$ there. Thus the kernel is zero until $t=D$ and one-dimensional thereafter. Modulo internal relations the basis at length $n$ consists of the $\max(0,n-D)$ translates of one tuple
\[(v_0,\ldots,v_D)\in W^{D+1},\qquad \sum_j z^jv_j=0.\]
Indeed both ends are nonzero by minimal length, so the translates are independent and the increments give the count. The highest coefficient shows $v_D$ spans $U_1$. If any type ends early it spans this same line. Use it to lift the last entry, giving $d=D+r-1$ also sufficient for internal relations. Then $T\le2D-1$.

Suppose all types have degree $r$. Use ordinary $d$, so $T=2D$ and the cut separates the first $D$ starts from the rest. Split $W$ into the spans of the one-start matroid components. Let $J_j$ index the nonzero projections of $v_j$. For each translate $i$ join into one group the local components $(i+j,a)$ with $a\in J_j$. The resulting connectivity gives exactly the global components. In fact lifting in fixed bases of the local components yields a circuit since its interval admits only one relation modulo internal ones and its selected points are locally independent. These lifts and internal relations span, so no circuit can connect different groups after taking transitive closure.

Every crossing component contains a translated group, since internal relations alone cannot cross the cut. There are exactly $D$ translated groups at length $T=2D$. If $J_j$ and $J_k$ intersect for $0<k-j<D$, groups zero and $k-j$ meet. Thus $b\le D-1$ and the cut suffices.

Otherwise distinct groups can meet only at distance $D$. Suppose length $2D+1$ is good. Every interval of starts is a flat by the nonzero end coefficients. Hence each interval of $D+1$ starts has exactly one closed circuit beyond its local pieces by Lemma~\ref{pieces} and the nullity difference. This extra circuit touches only local components in its group by the single-group description above. Take these translated circuits and all local pieces at arbitrary length. Their count equals nullity. Contract the local incidence trees. No extra circuit touches a tree twice, and two extras at distance $D$ share at most one tree, since either violation is visible within $2D+1$ starts. No tree touches three extras by the distance condition. Suppressing shared trees and removing leaves gives subgraphs of paths in each residue modulo $D$. Lemma~\ref{pieces} proves goodness. Since $2D+1\le3D-1$, this finishes the upper bound.

\textbf{Necessary conditions for equality.} For $w\ge2$ we have $r\le D-1$. Thus $h<D$ gives $T\le2D-2$ and first failure, if finite, at most $3D-2$. Equality in Theorem~\ref{sharp} therefore requires $h=D$ and $\dim W=w+1$, hence at least $w+1$ types. For $w=1$ a single type is independent at all lengths by its earliest coordinate. This proves minimality once the following examples are established.

\section{Extremal Configurations}\label{ext}

\subsection{Integer witnesses}
We prove attainability in Theorem~\ref{sharp}. Here the symbols
$A,B,P_j$ denote input coordinates of a linear map over $\mathbb C[z]$.

For $D\ge2$ and $w\ge2$ use the columns of the matrix acting on $(A,B,P_1,\ldots,P_{w-1})$, with $H=P_{w-1}$ and $S=\sum_{k=0}^{r-1}z^k$, by the outputs
\[A-B-z^{r-1}(z-1)H,\quad z^r A-P_1-z^r H-zS(A-B),\quad
P_{j+1}-z^rP_j\quad(1\le j\le w-2).\]
All columns have nonzero constant term and degree at most $r$. Setting outputs to zero yields $zS(A-B)=z^r(z^r-1)H$, hence $z^r A=P_1+z^{2r}H$. Substituting $P_1=z^rf$ into the chain gives precisely the multiples by $f$ of
\[g=(1+z^D,1+z^{D-1},z^r,\ldots,z^{(w-1)r})^t.\]
For $w=1,r\ge2$ use $(1+2z^{r-1},-1-z^r)$. Distinct root moduli give coprimality and kernel generator $(1+z^D,1+2z^{D-1})^t$. Neither matrix admits constant relations, proving nonproportionality.

The degree of a nonzero multiple is $D+\deg f$, so the first $N=\max(0,n-D)$ translates form a relation basis. A point occurs at most twice. Two supports share one point exactly at distances $D,D-1$ and otherwise none. At $N=2D-1$ the graph of shared points is the single cycle of step $D$ modulo $2D-1$ by coprimality. Shorter lists induce forests, as illustrated in Figure~\ref{fig:cycle}. Throughout this range each support has size $w+3$ and shares at most two points. Each other basis vector therefore contributes at least two uncancellable private coordinates outside a given support. Even adjoining any one outside point leaves just the original line of relations. This proves both minimal dependence and closure, including width one. Lemma~\ref{pieces} now gives first failure at $3D-1$. In fact closure holds indefinitely. If a multiplier has lowest exponent below $i$, the lowest terms in the first two entries both fall outside translate $i$. Likewise a highest exponent above $i$ forces two outside terms. Thus a relation supported there with at most one extra point is a scalar multiple of $z^ig$.

\begin{figure}[ht]\centering
\begin{tikzpicture}
\foreach \i in {0,...,6} \coordinate (p\i) at ({90-360*\i/7}:1.6);
\draw[thick,teal] (p0)--(p1) (p2)--(p3);
\draw[thick,blue,dashed] (p1)--(p2) (p3)--(p4) (p6)--(p0);
\draw[very thick,red] (p4)--(p5);
\draw[very thick,red,dashed] (p5)--(p6);
\foreach \i/\j in {0/0,1/4,2/1,3/5,4/2,5/6,6/3}
\node[circle,draw,fill=white] at (p\i) {\j};
\end{tikzpicture}
\caption{Translate indices for $D=4$. Solid edges have distance four, dashed edges three. Removing vertex 6 and its two red edges gives the path at length ten. Length eleven closes the cycle.}\label{fig:cycle}
\end{figure}
For $D=1$ take $x_i+x_{i+1},x_i+2x_{i+1}$. One pair is independent and two consecutive pairs form a circuit since any triple spans three coordinates. At length three the two such circuits are closed by the outside coordinates and share the middle pair. This accounts for the exceptional bound three.

\subsection{Exactly prescribed small lists}
Let $\rho$ be the rank of $M(z)$ over $\mathbb C(z)$. Length-$n$ relations are precisely polynomial vectors $f$ of degree below $n$ with $M(z)f=0$, by coefficient comparison. Full column rank thus gives perpetual independence. Otherwise we can reduce the width to $\rho$ simultaneously for all lengths.

Select $\rho$ independent rows by a matrix $R$. Choose an integer row $u=(1,t,\ldots,t^{w-1})$ avoiding orthogonality to the constant coefficient vectors of all columns. Each excludes at most $w-1$ integers. Add $su$ to the first row of $R$ to obtain $P$. Choose a nonzero maximal minor of $RM(z)$. The corresponding minor of $PM(z)$ varies affinely with $s$ and excludes at most one value. Nonvanishing of each constant coefficient in the modified row excludes at most one more per type. Some $s\in\{0,\ldots,m+1\}$ works. Then $PM(z)$ has the same rational row space, hence the same bounded-degree kernels. This preserves simplicity and all matroids.

Applying the unrestricted bound already proved at width $\rho\le m-1$ proves the stated fixed-list bound. For $2\le m\le w+1$ pad the width-$(m-1)$ witnesses with zero rows to attain it over the integers. In particular two types of lag bound two require just five starts even at width one hundred. This completes the proof of Theorem~\ref{sharp}.

\subsection{An early-ending type}

\begin{proposition}[An early boundary obstruction]\label{early}
For scalar types $x_i$ and $y_i=\sum_{s=0}^r b_s x_{i+s}$ with all coefficients nonzero and $r\ge2$, first failure is exactly $r+2$.
\end{proposition}

\begin{proof}
For $n\le r+1$ the forms $y_i$ reaching beyond the last singleton are coloops by descending elimination of their distinct last coordinates. At most one other $y_i$ remains, so nullity is at most one. At $r+2$ each of $y_0,y_1$ with its supporting singletons is a closed circuit, since every other form has a coordinate outside that interval. They share $r$ singletons.
\end{proof}

\subsection{Equality at the minimum number of types}

Write $B(D)=\max(3,3D-1)$. We classify first failure at $B(D)$ for
$m=w+1$. Smaller lists cannot attain it by the fixed-list bound
(for one type the translates are independent).

\begin{theorem}[Overlap counts]\label{equal}
Rank below $w$ over $\mathbb C(z)$ excludes equality
by width reduction. Otherwise divide the signed maximal minors of
$M(z)=\sum A_i z^i$ by their gcd to obtain $g$. Put $d=\max_j\deg g_j$,
$S_j=\operatorname{supp}g_j$ and
$c_b=\sum_j|\{x\in S_j:x+b\in S_j\}|$ for $b>0$.
Equality holds precisely when $d=D$ and
\[
\begin{array}{cl}
D=1& c_1=2\\
D=2& c_1\le1,\quad c_1+c_2\ge2\\
D\ge3& c_{D-1}=c_D=1,\quad c_b=0\ (0<b<D-1).
\end{array}
\]
\end{theorem}

\begin{proof}
Cofactor expansion gives the rational kernel line.
A reduced denominator multiplying $g$ must divide all its entries,
so the polynomial kernel is generated by $g$. Thus $N=(n-d)_+$
consecutive translates form a basis, where $x_+=\max(x,0)$.
At least two entries are nonzero. A multiple supported on translate
$i$ plus at most one extra point has multiplier proportional to $z^i$. A lower initial exponent leaves an external initial term in each
active type, and a higher final exponent likewise leaves final terms.
Hence these are closed circuits. By Lemma~\ref{pieces} goodness is equivalent
to their incidence graph being a forest.

Translates at distance $b$ share $c_b$ points, so repetition forces
failure by $N=b+1$. Three exponents $x,x+b,x+b+c$ in one type
give translates $0,b,b+c$ meeting pairwise at distinct points
$x+b,x+2b+c,x+b+c$, forcing failure by $N=d+1$.
Otherwise suppress shared points of degree two and discard leaves.
The resulting simple graph has edges of the indicated distances
on $0,\ldots,N-1$. At most one distance gives a forest forever.
Two distances $p<q$ give a cycle by $N=p+q$ via an orbit of step
$p$ modulo $p+q$. Thus $d=0$ never fails and finite failure is by
$\max(2d+1,3d-1)$ for $d>0$, forcing $d=D$ since minors have degree
at most $D$. For $D\ge3$ the smallest two distances must sum to at
least $2D-1$, forcing the stated pair. They give exactly one cycle
on $2D-1$ vertices by coprimality, with every proper prefix acyclic.
For $D=2$ survival at $N=2$ requires and suffices that $c_1\le1$,
excluding triples. Failure at three then requires a repeated two
or a triangle. For $D=1$ only a repeated one works.
\end{proof}

For example, the row $(1+z^2,1+2z^2)$ realizes repeated
distance two without any distance one. Its primitive relation is
$(1+2z^2,-1-z^2)^t$. At length five the shifts zero and two share
two points. The motivating example instead has $c_1=c_2=1$.

\subsection{Realizing the supports}
For a candidate of degree $D$, form the square matrix $\mathcal S$ with columns
the coefficients of $z^t g_j$, $0\le t<r$, in degrees $0$ through
$D+r-1$. Realizability is equivalent to invertibility and at least
two nonzero entries of $g(0)$. All matrices arise by taking ordered
bases of the rows $u$ of degree at most $r$ satisfying $ug=0$.

Indeed at equality of degrees the minors are constant multiples
(with signs) of the primitive entries, and $A_r$ has full row rank.
Every polynomial annihilating row is a rational combination of the
rows of $M$. Solving on each nonsingular minor shows the denominators
divide their gcd. Thus the combination is polynomial and its degree
is $r$ plus the largest multiplier degree for a nonzero row.
This proves injectivity and the basis assertion. Primitivity and
nonzero initial columns imply the condition at zero.
Conversely surjectivity represents $1$, proving primitivity.
Allowing multiplier degree $r$ adds $w+1$ columns and increases rank
by one by the top coefficient. The resulting kernel has dimension
$w$ and injective top coefficient map. Its basis matrix therefore
has full top rank and signed minors proportional to $g$ by a nonzero
constant by degree. At zero its kernel is the line of $g(0)$, excluding
zero columns. No constant relation exists since $D>0$.

For $D\ge3$ there are two binomials with supports $\{0,D\}$ and
$\{e,e+D-1\}$, $e=0,1$, and $w-1$ monomials since zero entries
would make $\mathcal S$ singular. For $w,r\ge2$ precisely two choices occur. Both have $e=0$, and the monomial exponents are either all $jr$ or all $jr-1$, $1\le j<w$.
In these two tilings all displayed coefficients may be arbitrary nonzero scalars.

Indeed for $w\ge2$, $e=0$, binomial columns are weighted edges of
the path beginning $D-1,0$ and then appending $D+t,t+1$ for
$0\le t<r-1$, finally appending $D+r-1$. Leaf elimination shows
that any one path unit vector completes the edges on that path.
Thus disjoint monomial intervals of length $r$ must cover
$[r,D-2]$ and one path vertex. For $r\ge2$ only the adjacent
left or right vertex works, giving the two tilings. Reflection
gives $e=1$ and no monomial starting at zero, hence is excluded.
For $r=1$, take $1,\ldots,D-2$ and one of $0,D-1,D$ for $e=0$,
or $2,\ldots,D-1$ and zero for $e=1$, by the same test.
For $w=1$ take $e=0$ and coprime binomials. A relation of degree
below $r=D$ exists exactly for a common factor by cancellation.

For $D=1$ take two independent full supports (independence refers
to their coefficient columns). For $D=2,w=1$ take coprime binomials
on $\{0,2\}$ and either $\{0,1\}$ or $\{0,2\}$.
For $D=2,w=2$ abbreviate sets by their digits. The lists are
\[
(02,01,j),\ j=0,1,2;\qquad (02,12,0);\qquad
(02,02,S),\ S=1,01,12.
\]
Repeated supports require independent columns. Lists are given up to permutation. Indeed triples are
excluded and one span-two pair is mandatory. With two such pairs
one must cover exponent one, and with one such pair the other pair
has span one and the singleton must respect the initial condition.
These choices give invertible matrices by expansion along the
singleton or the unique entry at exponent one.

\section{Low-Rank Criteria}\label{low}

In rank one it suffices to count terms. Rank two also requires a
boundary test. For an initial kernel basis, reduce $M$ to Smith form
over $\mathbb C[z]$. Take the columns of the unimodular right
transformation corresponding to zero columns of the reduced matrix.

\subsection{A support test for a one-dimensional kernel}

\begin{theorem}[One generator]\label{one}
Suppose
$m-\rho=1$. Take a primitive polynomial kernel generator $g$ and put
$h=\deg g$. Let $t$ count nonzero entries and $b$ count all their
nonzero terms, counting equal exponents in different entries separately.
Then every length is good if and only if $b\le t+1$. In that case there
are $(n-h)_+$ closed circuits, all of size $b$.
\end{theorem}

\begin{proof}
Clearing denominators and dividing by the entry gcd
gives $g$. A rational multiplier giving polynomial entries is polynomial
by Bezout. Thus the relations at length $n$ are exactly $fg$ with
$\deg f<n-h$, since a leading term survives in a highest-degree entry.
Under goodness the normalized closed circuits give a polynomial basis
by Lemma~\ref{norm}. Its sole vector differs from $g$ by a nonzero
constant. Its first $N$ shifts have $Nb$ incidences on at most
$N+(N+h)t$ vertices. The forest inequality and passage to the limit
give necessity.

Conversely simplicity forces $b\ge3$. At most one entry has two
terms and all other nonzero entries are monomials. There is a monomial
entry, which records the entire support of $f$ up to translation.
Hence a nonzero relation supported in one shift must be a scalar
multiple of that shift. These circuits are disjoint unless there is
a binomial entry. For exponent difference $\delta$ in that entry,
two distinct shifts intersect precisely at distance $\delta$, then
in one point. No point lies on three shifts. After removing private
points the incidence graph consists of subdivided paths indexed by
residues modulo $\delta$, apart from isolated vertices. The shift
count equals nullity, so Lemma~\ref{pieces} gives the circuit decomposition.
Counting the shifts gives the assertion.
\end{proof}

\paragraph{Two scalar columns.}
For the types $1$ and $P(z)$ with $P(0)\ne0$ and $\deg P=h>0$,
the primitive generator is $(-P,1)^t$. Theorem~\ref{one} permits
exactly one positive exponent in $P$. For $P=1+z^h$ the shifts
meet along paths of step $h$, giving one triangle per available shift.
If instead every coefficient through $h\ge2$ is nonzero,
Proposition~\ref{early} locates the failure at $h+2$.
The first two translates already share $h$ points. In the motivating
example both entries of the generator are binomials, and failure
requires three translates, since the two gaps are distinct.

\newpage
\subsection{Two polynomial generators and the right boundary}

\begin{theorem}[Two generators]\label{two}
Suppose
$m-\rho=2$. From any polynomial module basis $u,v$ of the kernel
form the list
\[
 (v_i u-u_i v)/\gcd(u_i,v_i),\qquad (u_i,v_i)\ne(0,0).
\]
All lengths are good exactly when some pair $G,H$ on this list
passes the following tests.
\begin{enumerate}
\item The determinant in basis coordinates is a nonzero constant.
\item Let $p,q'$ be the respective term counts minus the respective
numbers of used types, and $s$ the number of shared types.
Require $p,q'\le1$ and $p+q'+s\le2$. For $s=2$ require distinct
differences of exponents (first vector minus second) at the two types.
\item If a shared type $X$ occurs twice in $G$ at $a,a+D'$ and
once in $H$ at $c$, with $D'>0$, let $h,b$ be the respective
largest exponents away from $X$. Require $a\le h$ or $c\le b+D'$.
Test both orientations.
\end{enumerate}
If only test 3 fails, the first bad length is at most $M=\max(a+D',c)$.
\end{theorem}

\begin{proof}
Under universal goodness use the two normalized
generators of Lemma~\ref{norm}.

For either generator or both, $N$ consecutive shifts of $j$ generators
with total size $e$ on $t$ types have $Ne$ edges on at most
$N(j+t)+O(1)$ vertices. This proves the inequalities. Equal differences
give a four-cycle after suitable shifts. Each generator has at least
three terms by simplicity. The inequalities therefore leave a private type on each side, possibly binomial.

Killing a private coordinate of the opposite generator singles out
the module line of the desired generator, whose generator by Bezout
is exactly the displayed candidate up to a unit. This proves necessity
of the first two tests.

Conversely those tests give a basis of all finite relations on the
half-line by taking all nonnegative shifts. Its incidence graph is
a forest. Without sharing, a repeated type gives paths with step
the exponent gap. With one shared type, at least one generator has no repetition.
Its copies attach at just one point each after their private leaves
are removed. The remaining generator gives disjoint stars or paths
with leaves. With two shared types a nonbacktracking traversal from
one generator back to its kind changes the shift by the same nonzero
difference of differences at each such step.

At length $n$ only shifts below $n$ can contribute. On a private
coordinate the degree of the product with the multiplier is the
sum of degrees. Mark points with start at least $n$ as missing.
A missing leaf forces its incident relation coefficient to vanish.
Delete that relation and repeat, ignoring isolated points.
A missing point of degree two fixes a nonzero ratio and can be
contracted by combining the two relations to cancel it. The forest
precludes any other overlap, so sizes remain at least three and
the resulting forest basis represents exactly the constrained space.
If all missing points have degree at most two after pruning, this
proves goodness by Lemma~\ref{pieces}. Indeed each surviving relation is minimal. A connected group of $l$ active relation vertices with all their
neighbors has at least $l+2$ point leaves by edge counting. Outside
a chosen relation each such group touches its star in at most one
point, leaving uncancelled terms outside.

Degree at least three at a missing point requires precisely the pattern in test 3. At a surviving
missing $X_j$ of degree three the shifts are $j-a,j-a-D',j-c$.
Thus $j-a+h<n$, forcing $a>h$. The first shift also meets
$X_{j+D'}$. If $j+D'-c+b\ge n$, no $H$ can survive there or
farther right along this path. The finite path then peels from the
right. Hence $c>b+D'$ is necessary.

Conversely any surviving triple certifies failure. In this case
each generator has at least two private points at exponent zero. The minimum exponent is zero by primitivity and a single initial
term cannot cancel its nonzero initial block. All private types occur
once. Starting along each of the three branches, continue through
missing points by choosing one further surviving relation until
reaching a relation with no further missing neighbor. This terminates
in a finite forest since each relation has at most two shared points.
Cancel along each path except at the center. The three resulting
supports off the center are disjoint with at least two points each.
Any two paths give a closed circuit after central cancellation. Outside shifts have two private points outside the union, so cannot
enter even with one extra visible point allowed. Inside, the missing
equations determine all ratios uniquely. Two such closed circuits
share at least two points, contradicting Lemma~\ref{pieces}.

When test 3 fails, at $n=M$ use $X_n$ with the three shifts above
and extend the right branch by $H$ at $n+D'-c$. All private points
are visible by the strict inequalities and the left endpoint
$X_{n-D'}$ is visible. These branches survive pruning, proving
the bound and completing the equivalence.
\end{proof}

\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
for each candidate pair passing tests 1 and 2:
    if test 3 passes: return ALL GOOD
    for n = 1,...,M:
        take shifts 0,...,n-1 of both vectors
        while a missing leaf exists: remove its incident relation
        if a missing triple remains: return FIRST BAD n
return NOT ALL GOOD (use finite deletion for the length)
\end{verbatim}
\end{minipage}\par\medskip

\paragraph{A triple beyond the first omitted start.} Use independent unit columns $X,Y,U,S,T$ and add
$Y+S+(z^2-z^3)X$ and $U+T+z^4X$. Solving for the added columns
gives the basis, also obtained by killing their respective coordinates.
Here $M=4$. At length three the missing point $X_5$ joins offsets 1 and 2 of the
first generator and offset 1 of the second. The other endpoints
$X_4,X_6$ meet offsets 0 and 2 of the second. At lengths one
and two the first generator's largest endpoint is at most four
and the earliest possible triple is at four, requiring offset two.
Thus the first failure is three. Missing points beyond the first
omitted start matter.

\section{Stabilization and Generating Functions}\label{stab}

Assume goodness at every length. Let $p_d(n)$ count closed circuits
of size $d+1$, equivalently minimal equations of degree $d$ by Section~\ref{app}.
Write $p=(p_d)_d$, $c=\sum p_d$ for nullity,
$\Delta f(n)=f(n+1)-f(n)$ and $a$ for the first index from which
$\Delta c$ is constant. In kernel rank one, Theorem~\ref{one} gives $p_{b-1}(n)=(n-h)_+$ and all other counts zero. Thus $a=h$, as is the onset $s$ for the vector of counts.

\begin{theorem}[Stabilization]\label{onset}
Let $\rho$ be the rank of $M(z)$ over
$\mathbb C(z)$ and put $L=\min(a+r-q,\rho r)$. Then
$\Delta p\ge0$ componentwise and its first constant tail begins at
\[
s=\max(\{0\}\cup\{i+1:0\le i<L,\ \Delta p(i)\ne\Delta p(L)\}),
\qquad a\le s\le L\le wr.
\]
The maximum of $s$ at fixed width and lag bound is $wr$.
\end{theorem}

\begin{proof}
The suffix is a flat, so $\Delta p(n)$ counts closed
circuits of $E_{n+1}$ with minimum start zero, sorted by size.
The first-block images $L_t$ are nested and have dimensions $\Delta c(t)$.
Thus they stabilize at $a$. Matching first blocks recursively spans
each relation space by relations on at most $a+1$ consecutive starts.
Each expands by Lemma~\ref{pieces} inside a flat of points supported in columns
$[i,i+a+r]$ for some $i\ge0$. The resulting subset of the basis spans,
so every closed circuit occurs. Those starting at zero therefore lie
in the window with $i=0$, which is complete once $n\ge a+r-q$
since each point extends at least $q$ beyond its start.

For the second bound, Lemmas~\ref{norm} and~\ref{lift} give a
normalized basis with all starts at most $\rho r$. In particular the
estimate uses the rank of the polynomial matrix even when the
ambient width is larger.
For $n\ge\rho r$ every normalized circuit occurs closed in $E_{n+1}$.
Their first blocks span $L_n$ by the infinite expansion since positive
shifts project to zero. In the finite closed-circuit basis the suffix
members form a basis of the projection kernel by Lemma~\ref{pieces}. The remaining
members therefore project to a basis, leaving no room for any further
circuit starting at zero. This proves constancy. Summing over degrees
gives $a\le s$, and the last exceptional increment gives the formula.
Sharpness follows from the cyclic family below.
\end{proof}

\subsection{Exact onset and equality in the rank bound}

\begin{corollary}[Exact onset]\label{exact}
Let $H$ be the largest start among normalized
circuits, with default zero. Then
\[
 s=H=\min\{n\ge0:\Delta p(n)=\Delta p(L)\}.
\]
Thus after computing the target at $L$, binary search on $[0,L]$
takes $O(\log(L+2))$ vector comparisons.
\end{corollary}

\begin{proof}
Normalized relations project on block zero to a basis
of the infinite image. Indeed the positive shifts form a basis of
the kernel by translation. For $n\ge H$ all normalized circuits
are present and closed, so the finite projection argument above applies.
For $n<H$ choose a missing normalized circuit $C$ of size $b$.
Expand every finite closed circuit starting at zero of size at most
$b$ inside a finite column flat containing both lists of points
($E_{n+1}$ and $C$). If it is closed there it remains closed globally.
Otherwise Lemma~\ref{pieces} splits it recursively into strictly smaller circuits,
since each side contributes at least two points by simplicity.
After projection only normalized terms of size at most $b$ survive,
and none can be $C$. By independence this gives
\[
 \sum_{d<b}\Delta p_d(n)<\sum_{d<b}\Delta p_d(H).
\]
Hence the terminal vector cannot occur early.
\end{proof}

\subsection{Certifying the onset}
Put $D_*=\rho r$. Under the standing assumption, decompose $E_{D_*+1}$
once. Among closed circuits meeting start zero return the largest
start occurring anywhere on these circuits, defaulting to zero.
Indeed at any length $J>H$ these circuits are exactly the normalized
ones. All are present, and their projections already exhaust the
image basis. Thus to check goodness as well we can reuse the successful
decomposition at $J=\max(3,3wr-1)$ for positive lag by Theorem~\ref{sharp}. At lag zero one block suffices by direct sum.

For a rank-only check of the deletion record, let $S$ be the deleted
set, $X$ the current set and $R=X\setminus S$. Require $|S|\ge2$,
$\mathrm{rk}(X)-\mathrm{rk}(R)=|S|-1$ and unchanged rank on removing
each individual member of $S$ from $X$. Thus restrictions of relations to
$S$ form a line of full support. Require either dependence of $S$ alone
or independence with a designated point of $R$ in its span.
In the former case the spans intersect trivially, in the latter
precisely in the designated line by dimension. Reversing the steps
from an independent remainder thus reconstructs the circuit forest
by Lemma~\ref{pieces}, certifying completeness as well as the reported maximum.
With counts alone compare to $\Delta p(D_*)$ using false sentinel $-1$
and true endpoint $D_*$. At most $\lceil\log_2(D_*+1)\rceil$ midpoint
tests suffice. Total counts lose information. In the delay example
below the increments in degrees two and three change from $(1,1)$
to $(2,0)$.

\subsection{Fixed type count and near equality}

\begin{theorem}[Fixed dimensions and near equality]\label{near}
Suppose $r\ge1$ and put $k=m-\rho$.
For $k=0$ we have $s=0$. Otherwise $k\le\rho$. For $1\le k\le\rho$ the sharp maximum
at fixed $w,\rho,m,r$ is $(\rho-k+1)r$. In particular if $m>2w$ some length must fail.

Index the entries from zero. For $0\le u<r$, onset $s=D_*-u$ occurs exactly for $k=1$ with
primitive polynomial kernel generator, up to permutation and
independent constant rescaling of entries,
\[
 g=(1,z^{b_1},\ldots,z^{b_\rho})^t+\gamma e_h,\quad
 1\le h\le\rho,\quad \gamma\in\mathbb C^\times,
\quad b_0=0,
\]
\[
 1\le b_i-b_{i-1}\le r,\quad b_\rho=D_*-u.
\]
This condition implies goodness at every length and only
$p_{\rho+1}(n)=(n-b_\rho)_+$ can be nonzero.
\end{theorem}

\begin{proof}
The normalized relations freely generate the polynomial
kernel by grouping shifts, so there are $k$ by clearing denominators.
This settles the empty case. Their total size lies between $3k$ and
$m+k$ by simplicity and the forest estimate. Thus $k\le\rho$ and
each size is at most $m+k-3(k-1)=\rho-k+3$.
Sorted starts begin with two zeros by cancellation of constant terms.
Gaps exceeding $r$ separate the dependence into disjoint column
intervals. Hence a circuit of size $b$ ends by $(b-2)r$, proving
the bound by Corollary~\ref{exact}.

Above $D_*-r$ this forces $k=1$ and size $\rho+2$. The forest estimate
on used types forces all types to occur, one twice. After the initial
zeros all gaps are positive. If both occurrences were positive,
two entries would be constants. An invertible constant change of
columns would then give one zero kernel entry. Dropping its column
leaves $\rho$ columns of rank $\rho-1$. Signed maximal minors of
$\rho-1$ independent rows yield a nonzero relation of degree at most
$D_*-r$. Reinserting zero and undoing the change contradicts minimal
degree $s$ of the free generator. Thus the repeated type occurs at
zero, proving necessity.

Conversely all relations are $fg$ with $\deg f<n-b_\rho$.
Coordinate zero records the multiplier, so monomial shifts are circuits.
Only shifts at distance $b_h$ meet, at one point. Their incidence
forest consists of paths with leaves and isolated points. Lemma~\ref{pieces}
identifies this basis with the closed circuits and proves the counts.
To realize each support take rows $e_i^t-z^{b_i-b_{i-1}}e_{i-1}^t$
for $1\le i\le\rho$ and multiply on the right by $I-\gamma e_he_0^t$.
The inverse gives the stated generator. Constant columns are $-\gamma$
times unit vector $h$ followed by the identity, and positive kernel
degree excludes constant relations. For $u=1<r$ one gap loses one
unit, giving $\rho^2$ support patterns including the choice of $h$.

For general $k>0$ use this construction in rank $\ell=\rho-k+1$
with all gaps $r$. For each of $k-1$ fresh unit directions $v$
append $v,v+V_0$, where $V_0$ denotes the first constructed column.
Eliminating each fresh coordinate at each start adds exactly one
triangle attached at that translate of $V_0$. The forest criterion
gives goodness and
$p_d(n)=(k-1)n[d=2]+(n-\ell r)_+[d=\ell+1]$.
Brackets denote indicators. Pad with zero rows as needed.
\end{proof}

\paragraph{The endpoint in rank one.}
Return to the notation $h,b,t$ of Theorem~\ref{one}. For $\rho\ge2$, $r\ge1$ and kernel rank one, goodness at every length
with $s=(\rho-1)r$ is equivalent to $h=(\rho-1)r$ and
\[
 (b,t)\in\{(\rho+1,\rho),(\rho+1,\rho+1),(\rho+2,\rho+1)\}.
\]
Indeed $h\le(b-2)r$ by the gap argument for the circuit at length
$h+1$, and $t\le m$. The converse follows from Theorem~\ref{one}.
For $j=2,3$ take
\[
 A=\begin{pmatrix}1&-1&0\\0&-z-z^j&1\end{pmatrix},
 \qquad g=(1,1,z+z^j)^t .
\]
The outer columns certify rank two and direct multiplication verifies
the primitive generator. With $r=j$ the repeated type occurs only at
positive starts. This explains the strict cutoff in Theorem~\ref{near}.

\subsection{Length generating functions}
For the graded Betti polynomial over the ambient polynomial ring,
multiplicity and Hilbert series respectively use
\[
(b,f_d)=(1,1+ut^d),\quad(1,d),\quad((1-t)^{-m},1-t^d).
\]
The regular sequence and its Koszul resolution, derived in Section~\ref{app}, give
$F_n=b^n\prod_d f_d^{p_d(n)}$ including $F_0=1$.
Writing $\delta=\Delta p(L)$ and $Q=b\prod f_d^{\delta_d}$ gives
\[
\sum_{n\ge0} F_n x^n=\sum_{n<s} F_n x^n+
\frac{x^s F_s}{1-xQ}
\]
by substituting $p(n)=p(s)+(n-s)\delta$ on the tail.
In the Betti polynomial each coefficient of $u^jt^\ell$ is then polynomial in $n$ of degree
at most $j$ by binomial expansion. The common onset is optimal since
$j=1$ recovers $p$. The Hilbert ratio also detects every change. The least differing exponent in the product of $(1-t^d)$ detects
the difference at that degree. Multiplicity ratios can be checked
separately on the finite prefix.

\subsection{Bounds and a delay of arbitrary size}
For the types $e_1,e_i-z^r e_{i+1}$ ($1\le i\le w$, cyclic indices),
successive coordinate equations force the latter multipliers to be
$z^{(i-1)r}$ times the first of them, and the singleton multiplier
is then $z^D-1$ times that same parameter. At length $n$ the parameter has degree below $n-D$. Its monomials give a basis of circuits since the first cyclic type records the parameter itself. Supports meet only at distance $D$ in one singleton, forming paths after removing leaves. Lemma~\ref{pieces} and its gluing proof give goodness and closure, so $p_{w+1}=(n-D)_+$
is the only nonzero count and $s=D$. The worst onset for fixed
$w,r$ is therefore $D$.

For any positive integer $\lambda$ take $w=3,r=2\lambda$ and
\[
e_1,\ e_1+z^{2\lambda}e_2,\ e_3,\ e_3+z^\lambda e_2,\ e_2.
\]
Group each pair by the site of its $e_2$ term and each singleton
by its own site. Groups use disjoint coordinates. With a singleton
each available pair forms a triangle attached there. Without it,
two pairs form a four-circuit and one pair is independent.
Thus every length is good by Lemma~\ref{pieces}. Counting targets below $n$
and common targets at least $n$ gives exactly
\[
p_2=(n-\lambda)_++(n-2\lambda)_+,\qquad p_3=\min(\lambda,(n-\lambda)_+).
\]
Hence $c=2(n-\lambda)_+$ and $a=\lambda$, yet $s=2\lambda$. A four-circuit loses
closure when its missing singleton arrives. Equivalently these
examples split by residue modulo $\lambda$ into copies of the case $\lambda=1$.
For $\lambda=1$, the increments in degrees two and three are
$(1,1)$ at index one and $(2,0)$ thereafter.

\section{Applications to Algebraic Geometry}\label{app}

\subsection{Equations of the reciprocal space}
Fix $n>0$, put $N=mn$, $\rho_n=\operatorname{rank} E_n$, $c=N-\rho_n$, and let $V\subseteq\mathbb C^N$ be the image of simultaneous evaluation of the forms. The reciprocal linear space $Z$ is the affine closure of the coordinatewise inverse of $V\cap(\mathbb C^*)^N$. This open part of $V$ is dense since no form vanishes identically. Inversion on the torus is an involution, so $\dim Z=\rho_n$. A polynomial vanishes on $Z$ precisely when its reciprocal substitution vanishes as a rational function. Thus $R=\mathbb C[Z]$ is our algebra with its standard grading, a quotient of $S=\mathbb C[y_1,\ldots,y_N]$. Scalar dilation preserves $Z$, and its projectivization has dimension $\rho_n-1$.

By \cite[Theorem 1.3]{L}, $R$ is Gorenstein precisely at good lengths. Consequently Theorem~\ref{sharp} gives the same sharp threshold for the Gorenstein property of the homogeneous coordinate rings. This assertion concerns the whole graded ring, including the vertex of the affine cone.

Suppose now that the length is good. For each closed circuit $C_i$ choose a dependence with coefficients $\lambda_e$ and put
\[
 F_i=\sum_{e\in C_i}\lambda_e\prod_{f\in C_i\setminus\{e\}}y_f,
 \qquad d_i=|C_i|-1,\qquad 1\le i\le c.
\]
These equations generate the ideal. Indeed all circuit equations generate by \cite[Theorem 4]{PS}. To eliminate a gluing point $p$ from two circuits, write their equations as $\alpha U+y_p A$ and $\beta V+y_p B$, where $U,V$ are products of the variables on the two disjoint remainders. The mixed equation is
$\beta V A-\alpha U B$, obtained by subtracting $B$ times the first equation from $A$ times the second. Recursion along the decomposition proves the assertion. Since the height is $c$, these homogeneous generators form a regular sequence in the polynomial ring (equivalently extend them to a homogeneous system of parameters and use Cohen--Macaulayness).

\subsection{Numerical invariants and the resolution}
Successive multiplication by each nonzerodivisor gives a short exact sequence with source shifted by $d_i$. Hence
\[
 H_R(t)=\frac{\prod_i(1-t^{d_i})}{(1-t)^N}
 =\frac{\prod_i(1+t+\cdots+t^{d_i-1})}{(1-t)^{\rho_n}},
 \qquad \deg\mathbb P Z=\prod_i d_i .
\]
Indeed each numerator monomial shifts the same binomial Hilbert polynomial with leading coefficient $1/(\rho_n-1)!$. The Koszul complex resolves $R$ by regularity (successively take the mapping cone of multiplication). Its differentials have entries in the homogeneous maximal ideal, so it is minimal. In homological degree $j$ the module and graded Betti numbers are
\[
 K_j=\bigoplus_{|I|=j}S(-\textstyle\sum_{i\in I}d_i),\qquad
 \beta^S_{j,b}(R)=[u^jt^b]\prod_i(1+ut^{d_i}).
\]
Here $I\subseteq\{1,\ldots,c\}$. Thus the total ranks are $\binom cj$ and the last module has rank one. A successful deletion certificate recovers the degrees in reverse order, using $|S'|-1$ for a deleted circuit $S'$ and $|S'|$ for a set completed by its parent.

At four sites in the introduction the two closed circuits have size four and share only $b_1$. Thus $N=8$, $\rho_4=6$, and the projective fivefold has degree nine. We obtain
\[
 H_R(t)=\frac{1+2t+3t^2+2t^3+t^4}{(1-t)^6},\qquad
 0\longrightarrow S(-6)\xrightarrow{(-F_2,F_1)^t}
 S(-3)^2\xrightarrow{(F_1,F_2)} S\longrightarrow R\longrightarrow0 .
\]
The only nonzero graded Betti numbers are $\beta_{0,0}=1,\beta_{1,3}=2,\beta_{2,6}=1$. At five sites the new support meets the first at $a_2$ and the second at $b_2$. The forest criterion fails, so the three translated cubics cannot generate the height-three ideal.

\subsection{The reduced singular locus}
The equations also determine which coordinates vanish generically
on each singular component. Start with a circuit and attach each
further circuit at exactly one old point, retaining the common
point. Repeated attachment at the same point is allowed. Write
$B_1,\ldots,B_c$ for the pieces, $k_i=|B_i|\ge3$, and assume their
full-support relations span all relations. Adjoin one independent
form. Equivalently the incidence graph consists of a tree of circuits
and an isolated point. This is a finite configuration, with no
translation hypothesis.

\begin{theorem}[Degree for a tree of circuits]\label{sing}
Let $Y$ be the projective reciprocal variety of this augmented
configuration over $\mathbb C$, with $c\ge1$. Then
$\dim Y=1+\sum_i(k_i-2)$. The reduced singular locus is pure of
codimension two and
\[
 \deg(\operatorname{Sing}Y)_{\rm red}
    =\sum_{i=1}^c\binom{k_i}{3}\prod_{j\ne i}(k_j-1).
\]
A point of $Y$ is singular precisely when some piece contains at
least three zero coordinates.
\end{theorem}

\begin{proof}
Lemma~\ref{pieces} and the preceding equation argument apply to
any finite simple list. Here independence follows by removing
terminal pieces, and the rank count gives the stated dimension.
Work first on the affine cone with equations $F_i=0$.
Fix an exact set of zero coordinates. A piece cannot contain
exactly one zero, since then precisely one summand of its equation
survives. Call pieces with at least two zeros active. Their equations
vanish identically on this coordinate subspace.

The remaining equations involve only nonzero coordinates on the
stratum. Inverting these coordinates and dividing by monomial units
gives independent linear equations. Indeed, the incidence graph of
the remaining pieces is a forest. In a nontrivial linear combination,
a deepest participating piece in a tree rooted at a point contributes
at least two uncancelled nonparent coordinates. In particular no
coordinate is forced to vanish. The torus section is therefore dense
in the linear solution space before inversion. If $s_0$ coordinates
are zero and $a_0$ pieces are active, the stratum has codimension
$s_0-a_0$ in the cone.

Its closure is cut out by the specified coordinate zeros and just the
remaining circuit equations. To see this, realize the linear solution
space just described by its coordinate functions. The listed equations form a full forest basis of relations by
linear duality. In the subforest on the participating pieces and
all their incident coordinates, each connected component with $h$
pieces has at least $h+2$ coordinate leaves by the edge count of
Lemma~\ref{prune}. Every such leaf survives in the sum. Thus the
coordinate functions are nonzero and pairwise nonproportional.
Minimality of each piece follows as well, since an additional
participating piece farthest from it leaves two outside coordinates. Applying Lemma~\ref{pieces}
and the circuit equation argument again gives precisely the asserted
reciprocal closure, including any free coordinates. It is irreducible
of degree $\prod_{j\ {\rm inactive}}(k_j-1)$.

At a point of the stratum, inactive Jacobian rows remain independent
by inversion. Each row for a piece with exactly two zeros is supported
on those two columns, with both entries nonzero. Joining these pairs
gives a forest, since a cycle would lift through the corresponding
piece vertices. Leaf elimination proves independence of these rows,
on columns disjoint from the inactive rows. A piece with at least
three zeros gives a zero row. The Jacobian criterion for the complete
intersection now gives the pointwise test away from the vertex, and
hence on $Y$.

Root the incidence tree at a singular piece $B_i$ and choose exactly
three zeros there. For each other piece the point towards the root
is its entrance. If this is zero, choose exactly one further zero
in that piece. Otherwise keep all its new coordinates nonzero.
Keep the independent coordinate nonzero. The resulting strata have
$s_0-a_0=2$. Every singular point lies in such a closure. Choose the
root triple among its zeros and proceed downwards, always choosing
from its actual zeros when required. The remaining equations hold
at the original point by construction. Conversely the root triple
forces singularity throughout the closure. A generic zero set
recovers the unique triple-bearing piece and all choices. The
closures thus give distinct components of equal dimension. The
free coordinate ensures that all survive projectivization.

For a branch beginning at $B_j$, sum the component degree factors
within it with the entrance state fixed. For either state this sum
equals the product of $k_h-1$ over that branch. Induct from the
leaves. A nonzero entrance gives a factor $k_j-1$ from the equation,
while a zero entrance gives $k_j-1$ choices, each of weight one.
Child sums are independent of their entrance states by induction,
even when siblings share an entrance. Multiplying by the number
of root triples and summing over the root proves the formula.
\end{proof}

\paragraph{Application to a successful length.}
For several trees the affine cone is a product, with one free factor
per coloop. The Jacobian is block diagonal. Each singular component
comes from one singular factor times all the other factors, so their
degrees acquire the products of the remaining equation degrees.
This also follows directly by the stratum argument, keeping all
other trees nonzero generically. Consequently after adjoining one
independent form at a good length, the reduced singular degree is
\[
 \left(\prod_d d^{p_d(n)}\right)
 \sum_d p_d(n)\frac{\binom{d+1}{3}}{d}.
\]
The empty locus has degree zero. The same formula holds without the
extra form if the original rank is at least three, since then the
codimension-two cone components have positive dimension. In rank
two a cone vertex alone disappears on projectivization. In the
four-site example the formula gives $2\cdot4\cdot3=24$.
Under universal goodness the product on the tail is geometric and
the sum affine in $n$, by Theorem~\ref{onset}. Thus the length series
for the augmented singular degree has denominator dividing
$(1-Qx)^2$ after the finite prefix, with $Q$ the multiplicity ratio
of Section~\ref{stab}.

\subsection{Triangles on a tree}
For a tree $T$ on $v\ge2$ vertices take independent forms $X_i$,
the sums $X_i+X_j$ on edges, and one further independent form.
The edge relations span by eliminating the sum coordinates.
Writing $x_i,a_{ij}$ for reciprocal coordinates of vertices and edges,
respectively, gives the quadrics
\[
 x_i x_j-a_{ij}(x_i+x_j)=0 .
\]
Theorem~\ref{sing} gives degree $(v-1)2^{v-2}$ for the reduced
singular locus. More precisely a component corresponds to a connected
vertex set $S$ and a distinguished internal edge $e$. Starting at
the triple on $e$, a zero vertex propagates along each outgoing
edge by choosing either the next vertex or the edge coordinate as
the second zero. Thus the zero coordinates are the vertices of $S$,
the edge $e$ and the edges crossing out of $S$. Retain just the
quadrics on the induced forest outside $S$. If this forest has
$m(S)$ edges, the component has degree $2^{m(S)}$.

In particular the distribution is encoded by
\[
 D_T(z)=\sum_{S\ {\rm connected},\ S\ne\varnothing}
             (|S|-1)z^{m(S)} .
\]
This is a specialization of the connected-set statistics of
Aliste-Prieto et al.~\cite{tree}. With $b(S)$ boundary edges and
$H(x,y)=\sum_S x^{|S|-1}y^{b(S)}$ on the same sets, it equals
$z^{v-1}(x\partial_x H)(1/z,1/z)$ by partitioning the edges.
For computation, root the tree and let $s_i$ be the subtree size
at vertex $i$. With $j$ ranging over children, set
\[
 F_i(u,z)=\prod_j\bigl(z^{s_j-1}+uF_j(u,z)\bigr),\qquad
 D_T(z)=\sum_i z^{\max(0,v-s_i-1)}\partial_u F_i(1,z).
\]
Indeed, for a connected set with highest vertex $i$, an omitted
child contributes its entire subtree of outside edges, while a
retained child contributes one internal edge and a rooted choice.
The derivative marks one internal edge. The part above the subtree
is empty or connected, giving the prefactor. Computing just the
value and derivative uses $O(v^2)$ integer operations. Merging
parts of sizes $p,q$ costs $O(pq)$ by convolution and every vertex
pair is first merged once. Adding all the shifted arrays takes at
most another $O(v^2)$ operations.

These calculations concern the reduced locus. For example, take
two edges with common vertex coordinate $t$, leaf coordinates $x_i$
and edge coordinates $a_i$. Set $u_i=t-a_i$, $v_i=t+x_i$ for
$i=1,2$. The equations become $u_iv_i=t^2$. The maximal Jacobian
minors modulo the equations generate the products of one variable
from each pair $(u_i,v_i)$ and the products of $t$ with any one
of them. Thus $t^3$ belongs to this ideal while $t$ does not, by
homogeneity. The free coordinate preserves this example on a
projective chart. Counting the reduced components does not compute
this scheme structure.

\section{Topological Applications}\label{top}

Let $\mathcal U_n$ be the complex domain $\mathbb C^{w(n+r)}$ with all the hyperplanes removed. By Orlik and Solomon \cite[Theorem 5.2]{OS} its cohomology is the Orlik--Solomon algebra. The broken circuit face formula and Hilbert series identity \cite[Theorem 1.4]{T}, \cite[Section 2]{LR} give
$H_R(t)=P_{\mathcal U_n}(t/(1-t))$ at every length, with $P_{\mathcal U_n}(s)=\sum_j\dim H^j(\mathcal U_n;\mathbb C)s^j$. Indeed each face of size $j$ contributes $(t/(1-t))^j$ from monomials of exactly that support in the broken circuit degeneration. At good lengths this gives the finite product of \cite[Theorem 4.9]{LR}
\[
 P_{\mathcal U_n}(s)=(1+s)^N\prod_i\left(1-\left(\frac{s}{1+s}\right)^{d_i}\right).
\]
For the four-site example this is $(1+s)^2(1+3s+3s^2)^2$, giving $b_1=8$, $b_2=28$ and $b_6=9$. These are cohomology dimensions. Whether the repeated structure also gives finite tests for finer homotopy properties is a separate question.

For a universally good input take $\mathcal U_0$ to have Poincar\'e polynomial
one, and set
\[
 Q_{\rm top}(s)=(1+s)^m\prod_d
       \left(1-\left(\frac{s}{1+s}\right)^d\right)^{\delta_d},
 \qquad \delta=\Delta p(L).
\]
Writing $s_0$ for the onset in Corollary~\ref{exact} to avoid
confusion with the cohomological variable, we obtain
\[
 \sum_{n\ge0}P_{\mathcal U_n}(s)x^n=
 \sum_{n<s_0}P_{\mathcal U_n}(s)x^n+
 \frac{x^{s_0}P_{U_{s_0}}(s)}{1-xQ_{\rm top}(s)} .
\]
This follows by dividing consecutive products on the tail.
Since $Q_{\rm top}(0)=1$, expanding its powers in $Q_{\rm top}-1$
shows that for fixed $j$ the $j$th Betti number is eventually
polynomial in $n$ of degree at most $j$.

\section{Computational Experiments}\label{exp}

\subsection{Recognition and certificates}
We used exact arithmetic on the following finite samples. For width
two and lag at most one, form the twelve binary columns
$(a+bz,c+dz)^t$ with $(a,c)\ne(0,0)$. We took every unordered subset of three or four distinct columns, giving $\binom{12}{3}+\binom{12}{4}=715$ inputs. Table~\ref{tests} compares the
decision stage with the first failure.
\begin{table}[htbp]\centering
\caption{First failure for the 715 binary inputs.
The last column records universal success.}\label{tests}
\begin{tabular}{lrrrrrr}
\toprule
Stage & 1 & 2 & 3 & 4 & 5 & All good\\
\midrule
Window deletion &0&218&211&58&0&0\\
Labelled graph &0&0&0&52&12&0\\
Boundary &0&0&0&0&0&164\\
\midrule
Total &0&218&211&110&12&164\\
\bottomrule
\end{tabular}
\end{table}

We compared the decision, first-failure search and generated certificates
with a separate certificate checker. A further pass applied finite
deletion in order through the first failure or length five, the bound
from Theorem~\ref{sharp}. All answers agreed. The solver and generator
share code, and the sequential pass reuses the deletion routine.
The checker verifies the supplied relations or failing flat directly.
The implementation uses thresholds for the decision and bisection
after a boundary rejection. It searches sequentially after an earlier
rejection, whereas the fallback pseudocode uses bisection.
On three additional fixtures it accepted the original certificates
and rejected eight modified certificates in total. Three invalid
inputs were rejected at generation. The six-type example of
Section~\ref{six} reaches the boundary stage and fails at two.
The example following Theorem~\ref{two} fails at three.
These examples exercise a rejection absent from the binary sample.

\subsection{Transitions and circuit counts}
For all 35 positive pairs $(w,r)$ with $wr\le12$ we formed the integer
witnesses of Section~\ref{ext}. For the 45 scalar pairs
$1\le b<a\le10$ we used Proposition~\ref{dist}. At the predicted
first failure and one length earlier we checked the full nullity
against the translate count and checked rank one below cardinality
on each proposed support by integer elimination. Joining each
support to a fresh vertex and counting redundant unions gave
incidence cycle ranks zero before and one at failure in every case.
We also appended copies of the first and last rows of the witness
matrix for $wr\le4$ except $(1,4)$ and for $(2,3),(3,2)$.
In these nine cases the rational relation bases agreed before and
after padding at the predicted transition and its two neighbors,
with finite decisions good, bad, bad in that order.

For the two examples with $j=2,3$ in Section~\ref{stab}, exhaustive
subset ranks at length $j+3$ gave six and four circuits respectively.
For the motivating example at length five the count was nine.
In each case exactly three circuits were closed, all of size four.
We selected inclusion-minimal dependent sets and tested rank increase
on adjoining each outside point.

As a separate combinatorial test we enumerated unordered triples
of subsets of $\{0,\ldots,D\}$, allowing repetitions and empty
entries, requiring at least two active entries and both endpoints
in the union. For $D=1,\ldots,5$ the counts first attaining a cycle
at length $B(D)$ were $4,15,10,12,14$, respectively, using at most
$2D$ shifts. They agreed with the overlap tests of
Theorem~\ref{equal}, with $c_1\ge2$ in the abstract three-entry
case $D=1$. This checks supports only, without testing realizability.

\subsection{Reduced singular degrees}
For the four ordered triples of sizes
$(3,3,3),(4,4,4),(3,4,5),(5,3,4)$, attach the second polygon
along the first edge of the first, then the third along that edge,
another edge of the first, or a new edge of the second. Use the
graphic realization and omit the extra coloop in the computation.
We enumerated corank-two flats whose contraction has at least three
parallel classes, as in \cite[Corollary 26]{SSV}. Restoring the
coloop includes it in these flats. A flat omitting it would leave
a coloop and a rank-one part in the contraction. For each selected
flat we used the absolute M\"obius value from the bottom of the flat
lattice as its degree, by the broken circuit degeneration
\cite[Theorem 4]{PS} and the broken circuit count \cite[Section 2]{LR}.
Specifically, we initialized the empty flat at one and negated
the sum over strict lower flats at each step.
All twelve totals agreed with Theorem~\ref{sing}. Applying the same flat calculation directly to the four-site example gave 18 components of degree one and two of degree three, with total degree 24. Three
quadrilaterals on a common edge gave 81 linear components and
three of degree nine. Using a new edge of the second instead
gave 36 linear components, 18 of degree three and two of degree
nine. Both totals are 108.

For triangles we also compared component enumeration with the
derivative recurrence on 435 unlabelled trees on two through eleven
vertices. We generated trees by adding a leaf in every position,
deduplicating by canonical tree codes. Degree distributions agreed
in every case. These finite comparisons do not establish the general
identities.

\section{Extensions and Open Problems}\label{open}

\subsection{Two distances with a common divisor}
For integers $a>b>0$ choose scalar types $1+2z^b$ and $-1-z^a$. Write $g=\gcd(a,b)$ and $M=(a+b)/g$.

\begin{proposition}[Two distances]\label{dist}
First failure occurs at $n=a+g(M-1)+1$.
\end{proposition}

\begin{proof}
The root moduli differ, so all relations are polynomial multiples of $(1+z^a,1+2z^b)^t$. There are $N=\max(0,n-a)$ basic translates. Edges have distances $a,b$, so they stay within a residue modulo $g$. After scaling by $g$, each residue gives consecutive vertices with distances $a/g,b/g$. On $M$ vertices these form one cycle by the coprime step argument above. Any shorter interval induces a forest. Residue zero first reaches size $M$ at $N=g(M-1)+1$. Up to this instant every support has four points and at most two shared ones. The private-coordinate argument certifies closure and minimality throughout. Lemma~\ref{pieces} gives the claim.
\end{proof}

For example $(a,b)=(6,4)$ gives $g=2$, $M=5$ and failure at 15. The even translates $0,2,4,6,8$ close the first cycle. For inputs whose matroids are graphic at every length, the optimal bound remains open here. Prescribed orders and independent end constraints lie outside Theorem~\ref{sharp}.

\subsection{Independent end forms and the Skolem problem}
Adding forms at the two ends changes the problem. Here the end
forms are additional input data, supported in the first and last
blocks. They need not be coloops.
\begin{proposition}[Scope of the Skolem reduction]\label{skolem}
The Skolem problem for integer linear recurrences reduces in polynomial bit time to
existence of a bad positive length with prescribed end forms.
For the family constructed below, given its rational generating
triple, the converse reduction also holds.
\end{proposition}
\begin{proof}
 Let $M$ now denote a rational $p\times p$ matrix, $p\ge2$, $v$ a rational column and $\ell$ a nonzero rational row. We realize failure exactly when $\ell M^n v=0$. If $M$ or $v$ is zero substitute $(I,e_1,e_2^t)$, in the order (matrix, column, row), preserving the positive zero set.

Write $E_i$ for insertion in column $i$. Choose $u$ independent of $v$ with $Mu\ne0$ (try coordinate vectors and their pairwise sums). In the plane of $u,v$ take three directions $u+jv$ with $j\in\{0,1,2,3\}$ and nonzero image. At most one is forbidden. Complete $u,v$ to a basis using coordinate vectors, adding $u$ to each added vector with zero image. Let $S$ consist of the three directions and the $p-2$ added vectors. Repeat the $p+1$ forms
\[
 D_i(s)=E_{i+1}s-E_iMs,\qquad s\in S.
\]
Add a basis of $E_0\ker\ell$ at the left and $q=E_nv$ at the right. The full initial space and the step images form a direct sum by elimination from the last column. Before adding $q$ the configuration therefore consists of independent summands, one triangle per step and singleton directions. Now
\[
 q=E_0M^nv+\sum_{i=0}^{n-1}D_i(M^{n-1-i}v).
\]
If the scalar is nonzero, $q$ is a coloop. Otherwise nullity rises from $n$ to $n+1$. Every circuit through $q$ must represent the last plane component $v$ using two triangle points, hence spans the omitted third point. The configuration is simple since $v$ misses all three directions. At most $n$ closed circuits remain, contradicting Lemma~\ref{pieces} for a good list.

For instance take $Me_1=e_1+e_2$, $Me_2=e_2$, $v=e_1$, $\ell=(-N,1)$ for any positive integer $N$. The scalar is $n-N$. One form at each end thus permits an arbitrarily late isolated failure with fixed repeated types.

The Skolem problem asks whether an integer linear recurrence sequence has a zero at any index $n\ge0$. Under the convention of \cite[(1.1), Problem 1.1]{sk}, stack successive terms from index zero, shift by the companion matrix and read the first coordinate. Pad order one by a dummy zero coordinate. An initial zero is handled by a fixed all-failing instance. Otherwise the positive lengths suffice. This reduces Skolem to existence of a bad length, with the complementary reduction for universal success.

Conversely, \emph{given the generating data} $(M,\ell,v)$, clear denominators separately to obtain $A,r',b'$ and form $s_k=r'A^{k+1}b'$ for $k\ge0$. Scaling preserves zeros. Factor the characteristic polynomial as $X^d g(X)$ with $g(0)\ne0$. Check the first $d$ terms separately. A zero gives a fixed yes-instance, as does constant $g$, since Cayley--Hamilton annihilates the tail from $s_d$ by $g$. Otherwise pass that tail with recurrence $g$ to Skolem. The oldest coefficient is now nonzero. Omitting the prefix could lose the only zero, as for $A=\operatorname{diag}(J_2(0),1)$ with upper Jordan block, $b'=e_2+e_3$, $r'=(-1,0,1)$, whose first term is zero and every later term is one.

Both transformations have polynomial bit cost. Basis completion and kernel extraction use rational elimination, the characteristic polynomial can be interpolated from determinants at $0,\ldots,p$, and powers through $p$ have polynomial bit length by repeated multiplication.
\end{proof}

\subsection{Remaining questions}
The converse in Proposition~\ref{skolem} requires the generating data and does not cover arbitrary end-constrained inputs. Neither undecidability nor general Skolem hardness with just one form at each end follows. For free ends, what is the optimal test length when exactly
$m>w+1$ types are required? Can one avoid expanding a degree window
when the exponents are given in binary? Finally, the component
calculation in Theorem~\ref{sing} leaves open how to recover the
embedded components of the Jacobian scheme for general circuit trees.

\section*{Formal verification in Lean}

The Lean~4 development and a guide matching statements to declarations
are available at
\url{https://github.com/satoof2/strip-nbc}.
The development covers Theorems~\ref{rec}, \ref{bits}, \ref{sharp},
\ref{equal}, \ref{one}, \ref{two}, \ref{onset}, \ref{near} and \ref{sing},
Propositions~\ref{early}, \ref{dist} and \ref{skolem}, and
Corollary~\ref{exact}. It proves the forest criterion and connects it
to generation of the reciprocal ideal by a regular sequence in finite
coordinates. The computational experiments and the discussion of
topological applications lie outside this verification.

For Theorem~\ref{rec}, the formal resource bounds apply to the final
threshold decision on a prepared graph with $e$ edges. The model charges
at most $9e$ integer additions, $10e$ subtractions and $54e$ comparisons.
Every state represented in the abstract storage model uses at most
$420e+371$ words, including the input. This bound concerns the modeled
states only and makes no assertion about memory allocated by the Lean
runtime. For Theorem~\ref{bits}, separate deterministic tape machines
produce and check a canonical certificate for a valid dense rational
input. The checker handles arbitrary candidate bit strings.

For Theorem~\ref{sing}, the formalization detects singular points by
projective tangent dimension and computes the degree of the reduced
locus from the leading asymptotic term of its Hilbert function.
For Proposition~\ref{skolem}, the reverse reduction takes the generating
triple as input. Its verified implementation recovers the characteristic
coefficients from traces of powers via Newton's identities.

\end{document}